\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage{tikz}
\usepackage{algorithm,algpseudocode}
\definecolor{cutblue}{HTML}{174D73}
\definecolor{cutgreen}{HTML}{00675E}
\definecolor{cutred}{HTML}{A34220}
\usepackage[colorlinks=true,linkcolor=cutblue,citecolor=cutgreen,urlcolor=cutblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Tight Quantum Query Bounds for All-Pairs Minimum Cut and Maximum Flow}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\OO}{\widetilde O}
\newcommand{\one}{\mathbf{1}}
\newcommand{\partn}{\mathcal P}
\newcommand{\flip}{\mathbin{\triangle}}

\algrenewcommand\algorithmicindent{1.35em}
\newcommand{\equalmark}{\textsuperscript{$\ast$}}
\newcommand{\corrmark}{\textsuperscript{$\dagger$}}
\newcommand{\contactemail}{liusc3@sustech.edu.cn}
\newcommand{\paperauthors}{%
  Tianhang Lu\equalmark\hfill
  Runtian Ren\equalmark\hfill
  Shengcai Liu\corrmark\hfill
  Ke Tang}
\newcommand{\paperaffiliation}{%
  Guangdong Provincial Key Laboratory of Brain-Inspired Intelligent Computation\\
  Department of Computer Science and Engineering\\
  Southern University of Science and Technology, Shenzhen 518055, China}
\author{\paperauthors}
\hypersetup{pdfauthor={Tianhang Lu, Runtian Ren, Shengcai Liu, Ke Tang}}

\begin{document}
\hypersetup{pageanchor=false}
\begin{titlepage}
\centering
\vspace*{0.09\textheight}
{\LARGE\bfseries Tight Quantum Query Bounds for\\[5pt]
All-Pairs Minimum Cut and Maximum Flow\par}
\vspace{1.5em}
{\large\makebox[0.76\textwidth][s]{\paperauthors}\par}
\vspace{0.9em}
{\small\setlength{\baselineskip}{13.5pt}\paperaffiliation\par}
\vspace{0.4em}
{\small\href{mailto:\contactemail}{\texttt{\contactemail}}\par}
\vspace{0.55em}
{\footnotesize
  \equalmark\,Equal contribution.\qquad
  \corrmark\,Corresponding author.\par}
\vspace{2.4em}
\begin{minipage}{0.91\textwidth}
\setlength{\parindent}{1.3em}
\centerline{\large\bfseries Abstract}
\medskip
\noindent
How much more information does it take to exhibit maximum flows
than to know their values? For a simple unweighted undirected graph
given by adjacency arrays, we construct a Gomory--Hu tree with
$\Theta(n^{3/2})$ quantum queries. For every fixed nonempty
family of pairs involving $u$ distinct vertices, the complexity of
returning a separate explicit maximum flow for each pair is
$\Theta(n^{3/2}+nu)$. The lower bound allows fractional flows.
In particular, we can exhibit flows between every two of
$\lfloor\sqrt n\rfloor$ terminals at the cost of one cut value.

We learn a partition and a sparse subgraph before seeing the pairs.
For each cheap cut in the subgraph, moving a small set of vertices
makes the shore a union of parts. Each of these moves individually
reduces the initial cut cost in every intermediate graph between
the subgraph and the input.
Completing internal degrees with stars preserves all minimum shores.
Adding just the terminal rows to the subgraph lets us recover actual
flows. The same guarantee gives a sharp $\Theta(n^{3/2}+nK)$ bound
for learning all pair values under every batch of at most $K$ edits,
for $0\le K\le n$.

We also determine the query complexity of explicit flows for every
exact edge count and every fixed request graph. On sparse inputs
the size of a maximum matching of requests controls the search cost.
On nearly complete inputs we simulate a smaller simple graph
to preserve minimum cut values after contraction and route the
resulting imbalances inside a sampled dense core.
\end{minipage}
\end{titlepage}
\hypersetup{pageanchor=true}
\section{Introduction}

Suppose we know every minimum cut of every pair of vertices in an
undirected graph. We know both shores as sets of vertices and the
number of edges between them. How much more do we need to learn
to exhibit a maximum flow for a given pair $s,t$?

Even the degrees and the two adjacency rows of $s,t$ can leave
this question undecided. Let $C=\{s\}\cup X\cup Y$ induce a clique,
where $|X|=|Y|=d\ge3$. Add three vertices $a,p,t$ and the edge $at$.
Join $a$ to $X$ and $p$ to $Y$ in one graph, and exchange $X$ and
$Y$ in the other (Figure~\ref{fig:pair}). All degrees and the sorted
rows of $s,t$ agree. The only edge leaving $C\cup\{a,p\}$ is $at$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  vertex/.style={circle,fill=cutblue,inner sep=2pt},
  special/.style={circle,draw=cutblue,fill=white,inner sep=1pt,minimum size=15pt}]
\foreach \shiftval/\side/\name in {0/1/G_1,7.7/-1/G_2}{
\begin{scope}[xshift=\shiftval cm]
  \fill[cutblue!5,rounded corners=7pt] (-.26,-1.23) rectangle (3.07,1.23);
  \node[font=\small] at (.22,1.01) {$\name$};
  \node[font=\small,text=cutblue] at (.22,-.96) {$C$};
  \node[special] (s) at (.4,0) {$s$};
  \node[special] (a) at (4.45,{.72*\side}) {$a$};
  \node[special] (p) at (4.45,{-.72*\side}) {$p$};
  \node[special] (t) at (5.97,{.72*\side}) {$t$};
  \draw[cutblue,very thick] (a)--(t);
  \foreach \setname/\sign in {X/1,Y/-1}{
    \node[text=cutblue,fill=cutblue!5,inner sep=1pt] at (1.43,{.91*\sign}) {$\setname$};
    \foreach \i in {1,2,3}{
      \coordinate (\setname\i) at (2.53,{.72*\sign+(\i-2)*.32});
      \draw[cutblue!65,semithick] (s)--(\setname\i);
      \ifnum\sign=\side
        \draw[cutgreen,very thick] (\setname\i)--(a);
      \else
        \draw[cutred,thick,dashed] (\setname\i)--(p);
      \fi
      \node[vertex] at (\setname\i) {};
    }
  }
\end{scope}}
\end{tikzpicture}
\caption{Two inputs with identical minimum shores for every pair.
Inside the shaded clique $C$ only the edges at $s$ are drawn.
The neighbors of $a$ in the clique switch from $X$ to $Y$.
Every $s$--$t$ flow of value one must send one net unit from the
clique to $a$.}\label{fig:pair}
\end{figure}

For a pair involving $t$, the unique minimum cut isolates $t$,
since every other edge lies on a cycle. For all other pairs $t$
stays with $a$ in every optimum. Contract $at$. Every minimum cut
now isolates a terminal. Indeed, splitting $C$ with at least two
vertices on each side costs at least $2(2d-1)$, more than the
maximum degree $2d+1$. A singleton split of $C$ costs $2d$ in
clique edges alone. Putting $a$ or $p$ with that singleton adds
at least $d-1$ crossings. Finally, if $C$ stays intact, putting
both $a,p$ opposite it costs $2d$, whereas a separated terminal
among $a,p$ can be isolated for $d$.

The contracted degrees are $d$ at $a,p$, $2d$ at $s$, and $2d+1$
on $X\cup Y$ in both graphs. The optimum cuts isolate a terminal
of smaller contracted degree, with both choices possible on a tie.
Lifting puts $t$ with $a$ in either graph. Thus all pair values
and all minimum shores agree. Yet the common edges leave $C$
disconnected from $t$. No explicit flow on labeled edges attains
the common value one on both inputs.

\subsection{Our Contributions}

We count quantum queries to degrees and individual entries of the
adjacency arrays of a simple unweighted undirected graph. Each
request specifies two distinct vertices and needs its own explicit
maximum flow, with capacities reset between requests. Let $R$ denote
the public undirected graph of requests, ignoring repetitions and
orientations, and let $u$ count its nonisolated vertices.

\begin{theorem}\label{thm:main}
On $n$ vertices the bounded-error quantum query complexities are
\[
\begin{array}{ll}
\text{Constructing a Gomory--Hu tree} & \Theta(n^{3/2}),\\[2pt]
\text{Exhibiting flows for any fixed nonempty } R & \Theta(n^{3/2}+nu).
\end{array}
\]
One prescribed value already requires $\Omega(n^{3/2})$ queries.
The flow lower bound holds for fractional output.
\end{theorem}

Consider two lists of $r$ distinct requests, one a star and the other
all pairs on a smaller set. At $r=\Theta(n)$ the first can cost
$\Theta(n^2)$ while the second costs only $\Theta(n^{3/2})$.
Reversals and repetitions cost no extra queries.
In the worst case over lists of integer length $1\le r\le n$, the
answer is $\Theta(n^{3/2}+nr)$, even with a common sink.
We count graph queries separately from writing the answers.
With classical writes and coherent reads of logarithmic-bit words,
the tree or one integral flow takes $n^{3/2+o(1)}$ total time.

\paragraph{Updates.}
A single classical record also answers questions about graphs obtained
by changing the input. Every batch starts at the original graph. Each
insertion or deletion is promised legal at the time it is applied.

\begin{theorem}\label{thm:updates}
For integers $0\le K\le n$, preprocessing a graph to answer all pair values after
every legal batch of at most $K$ edge insertions and deletions takes
$\Theta(n^{3/2}+nK)$ quantum queries. The output is classical and must
work simultaneously for all batches without further graph queries.
The lower bound holds for a single fixed pair and insertions alone.
\end{theorem}

The same upper bound permits up to $n$ edits in total if at most
$K$ touch each vertex. Thus a matching of edits costs as much to
prepare for as a single edit. The record determines all updated
minimum shores. Reading the two original terminal rows also suffices
to recover an updated maximum flow.

\paragraph{Exact edge counts.}
Let $\nu$ denote the maximum matching size of $R$. With very few edges
it suffices to start exploring at the endpoints of a maximum request
matching, since they cover every request. With very few missing edges
the task becomes one of finding exceptions to known neighborhoods.

\begin{theorem}\label{thm:density}
Fix any nonempty $R$ and supply the exact edge count $m$.
The adjacency rows have arbitrary fixed orders.
For all sufficiently large $n$, put $h=\binom n2-m$.
The worst-case quantum query complexity of exhibiting the flows
is given below, up to absolute factors. The upper bounds give integral
flows and the lower bounds allow fractional flows.
\[
\begin{array}{ll}
\toprule
\text{Input promise} & \text{Queries}\\
\midrule
m=0\ \text{or}\ h=0 & 0\\
1\le m<n & m+\sqrt{m\nu}\\
m\ge n,\ h\ge n/8 & \min\{m,nu+(h/n)^{3/2}\}\\
1\le h<n/8 & \min\{u,h\}\sqrt{nh}\\
\bottomrule
\end{array}
\]
\end{theorem}

At $m=n$ both adjacent expressions have order $n$, and at $h=n/8$
both have order $nu$. With only an upper bound $M$ on $m$, the
cost is zero for $M=0$, of order $M+\sqrt{M\nu}$ for $1\le M<n$,
and of order $\min\{M,n^{3/2}+nu\}$ for $n\le M\le\binom n2$.

\subsection{Our Techniques}

\paragraph{One partition for many cuts.}
Before seeing the terminals we learn a partition and every edge
between parts. For every minimum shore of every pair, each part
has at most one vertex on one of its sides. In such a split the
internal degree of that vertex counts exactly the internal crossings.
We can consequently encode all minimum shores by weighted stars.
To obtain a common partition, we run a grouping procedure that
protects a fixed cut with constant probability. One witness cut
per separable pair suffices to analyze all runs together. Charging
each boundary edge to the many runs that separated its endpoints
lets us learn just one boundary.

\paragraph{Keeping enough original edges.}
In Figure~\ref{fig:pair} the same star representation works for
both inputs. To carry a flow we must also retain edges inside the
parts. The obstacle is a shore that becomes cheap only after we
discard edges. We show that every cheap shore of the retained
subgraph can be made a union of parts by moving a few vertices.
Each move individually improves the starting shore even after
arbitrary original edges are added back. Hence in an optimum after
completing the two terminal rows, only terminals may have to move.
Their rows account for all the crossings we might otherwise miss.

A cheap shore of the subgraph can be expensive in the input.
At scale $b$ we group vertices that agree on stable cuts of cost
up to $b^2$. Stability limits the fraction of neighbors across the
cut at each high-degree vertex. For $K=0$ the target sampling
fraction on the boundary is proportional to $n/b^2$. Doubling $b$
halves the upper bound on the main search term. To pay for crossings
lost when we undo the moves, we size an extra sample in each row
according to the largest sampled boundary degree at that vertex
over all scales.

\paragraph{How much can a flow reveal?}
A saturated source reveals its entire neighborhood. We encode
independent choices in the rows of many sources, using a spanning
forest of $R$ to keep the chosen sources separate from their
requested partners. In nearly complete graphs we hide a matching
of missing neighbors by permuting the rows. An isolated component
of order $h/n$ can force another $\Omega((h/n)^{3/2})$ queries
when $h/n$ is large. For the upper bound we simulate a simple
graph of this order on the low-degree rows and route the imbalances
left by contraction through a sampled dense core.
Sections~\ref{sec:density}--\ref{sec:missing} give the classification.

\subsection{Related Work}

Lu, Ren, Liu and Tang~\cite{cutdense,cut} give sharp quantum query
bounds for a prescribed pair in adjacency arrays. Their grouping
theorem~\cite[Theorem 2.1]{cut} protects a partition fixed before
sampling. We use their sampled labels and two merging rounds.
The frequency argument makes the partition simultaneous, and the
additional row samples control cuts of the retained graph.

Abboud, Krauthgamer and Trabelsi~\cite{akt} introduced friendly
cut sparsifiers. Kenneth-Mordoch and Krauthgamer~\cite{kk} use a
star transform to encode all minimum shores and obtain a cut tree
with $\OO(n^{3/2})$ classical cut queries. Their robust construction
also handles $\Theta(\sqrt n)$ edits at a linear cut threshold
\cite[Lemma 4.3 and Section 5.3]{kk}. We charge for acquiring a record for each budget $K$.
For one edge change, Baswana and Pandey~\cite{bp} study space and
response time. Linear-space structures now handle insertion
sensitivity~\cite{bkp} and single failures~\cite{bpp}.
Lee and Fan~\cite{lf} give a quantum algorithm preserving directed
strong connectivity under all single failures.

Buraczewski and Gawrychowski~\cite{bg} recover one maximum flow
with $O(n^{3/2}\log n)$ deterministic cut queries. Each such query
counts all edges crossing a given shore. Our algorithm learns
original edges by local array access and reuses them across requests.
The layered obstruction of~\cite[Lemma 1.8]{kk} motivates our
single-request lower bound at a prescribed edge count.

Senge~\cite[Sections 10.12.4, 10.12.5 and 10.33.41]{laif} reports,
as claims, $\OO(n^{7/4})$ array queries and $n^{7/4+o(1)}$ time
for a cut tree in general, with exponent $3/2$ on dense near-regular
graphs, and a separate flow algorithm whose time depends on the
flow value. Our $n^{3/2+o(1)}$ time bound for a tree or one flow
holds for all simple unweighted undirected graphs.

\paragraph{Model and notation.}
Let $G=(V,E)$ denote the input, with $n\ge2$ vertices and $m$ unit edges. A reversible query returns the degree $d_x$ or the
neighbor at a specified position of row $x$, by exclusive or into an
answer register. Each row has an arbitrary fixed order. An invalid
position returns a null symbol. All outputs are classical. For a list of requests all answers must be
correct on the same run. We count the
worst-case queries, including on failed runs, and require success with
probability at least $2/3$ on every input. The notation $\OO$ suppresses
polylogarithmic factors in $n$.

Write $c_D(S)=|\delta_D(S)|$ for the number of edges crossing
$S\subseteq V$ in a graph $D$, and use $c(S)$ for $c_G(S)$.
For distinct $s,t$, an $s$--$t$ shore contains $s$ and excludes $t$.
Let $\lambda_{st}$ denote its minimum cost in $G$. A Gomory--Hu
tree~\cite{ghoriginal} on $V$ gives $\lambda_{st}$ as the least weight
on the tree path from $s$ to $t$. Deleting each tree edge must also
give a minimum cut of its endpoints. We represent an integral flow by
listing its oriented unit edges by endpoint labels, with zero on omitted edges. For fractional output list the nonzero
signed amounts relative to fixed edge orientations, each of absolute
value at most one. Flow is conserved away from the terminals. We allow disconnected inputs.

\section{Two Ways to Complete a Sparse Graph}\label{sec:complete}

Fix an integer $0\le K\le n$ and put $k=\max\{\lceil\sqrt n\rceil,K\}$. The following statement makes
no reference to terminals. For a partition $\partn$, call an edge
external if its ends belong to different parts, and internal otherwise.

\begin{theorem}\label{thm:certificate}
With probability at least $9/10$ we can construct a partition $\partn$
of $V$ and a spanning subgraph $H\subseteq G$ containing every external
edge, with the following property. For each $S\subseteq V$ with
$c_H(S)<4n$ there is a set $F$ with $|F|<k$ such that
\begin{enumerate}
\item $S\flip F$ is a union of parts of $\partn$,
\item for every $H\subseteq D\subseteq G$ and every $x\in F$,
\begin{equation}\label{eq:gain}
 c_D(S)-c_D(S\flip\{x\})> k .
\end{equation}
\end{enumerate}
The algorithm learns all degrees, uses $O(n+\min\{m,nk\})$ queries
and returns $O(nk)$ edges. With classical writes and coherent reads
of logarithmic-bit words it takes $\OO(nk)$ time.
\end{theorem}

Here $\flip$ denotes symmetric difference. The improvements
in~\eqref{eq:gain} are measured at the same starting shore $S$.
The same $F$ works for all intermediate graphs $D$. In particular,
$c_D(S)<4n$ suffices since $c_H(S)\le c_D(S)$.

\subsection{Cut values and all minimum shores}\label{sec:stars}

Call an $s$--$t$ shore relevant if $c(S)\le\lambda_{st}+K$.
Such a shore has cost at most $n-1+K<4n$. Apply
Theorem~\ref{thm:certificate} with $D=G$. No nonterminal can satisfy
\eqref{eq:gain}, since moving it would give an $s$--$t$ cut of cost
less than $\lambda_{st}$. Thus all nonterminals in a part agree on
their side. Since the two terminals lie on opposite sides, at least
one side of every part contains at most one vertex.

Keep all external edges. For each part $C$ add a new vertex and join
it to each $x\in C$ with weight
\[
 a_x=d_x-|\{xy\in E:y\notin C\}|.
\]
Omit spokes of weight zero. We know every $a_x$ from the external
edges and the degrees. Write $J$ for the resulting weighted graph.
For a fixed shore $S$ of original vertices, minimizing over the sides
of the new vertices gives projected cost
\[
 h(S)=|\{xy\in\delta_G(S):xy\text{ external}\}|
 +\sum_{C\in\partn}\min\left\{\sum_{x\in C\cap S}a_x,
                                  \sum_{x\in C\setminus S}a_x\right\}.
\]
Each internal crossing contributes one to both sums in its part.
The smaller sum therefore bounds the number of internal crossings
from above, with equality when one side contains at most one vertex.
This is the star transform of Kenneth-Mordoch and
Krauthgamer~\cite{kk}. We have proved
\begin{equation}\label{eq:dominate}
 h(S)\ge c(S)\quad\text{for all }S,\qquad
 h(S)=c(S)\quad\text{for every relevant }S .
\end{equation}

For a batch of at most $n$ legal edits, at most $K$ at each vertex,
take any updated minimum shore $S$. Its original cost is at most
$n-1+n<4n$ by the updated singleton bound. Apply the certificate
with $D=G$. An edit can change the gain at $x$ only if it touches
$x$, and then by at most one. Thus moving any $x\in F$ would still
improve the updated cut, so $F\subseteq\{s,t\}$.

Apply each external edit directly to $J$. For an internal insertion
or deletion adjust the two endpoint spokes by $+1$ or $-1$,
respectively, treating absent spokes as zero. Legality ensures
that the resulting weights are the new internal degrees. The updated
star graph therefore dominates every shore and is exact at every
updated optimum. This proves the upper bound of
Theorem~\ref{thm:updates}, including the stronger incidence guarantee.
The star graph retains all minimum shores. Section~\ref{sec:time}
shows how to extract a tree on $V$ giving values and fundamental cuts.

\subsection{A subgraph carrying an actual flow}\label{sec:flows}

Read the two original rows of $s,t$ and let $D$ denote $H$ with all
their incident edges added. Given a legal batch, apply its insertions
to $D$ and remove a deleted edge whenever present. Denote the updated
graphs by $D'$ and $G'$. Throughout the batch the smaller graph remains
a subgraph of the larger one.

Take any minimum $s$--$t$ shore $S$ of $D'$. Its starting cost satisfies
\[
 c_D(S)\le c_{D'}(S)+n\le n-1+n<4n .
\]
Since $c_H(S)\le c_D(S)$, fix $F$ from Theorem~\ref{thm:certificate}
for this same $S$ throughout the batch. At most $K$ edits affect
each gain, so every $x\in F$ would still improve the cut in $D'$. Only the two terminals
can belong to $F$. Every edge of $G$ crossing $S$ is now accounted
for in $D$. It either crosses between parts or touches a terminal.
The crossing sets remain equal throughout the edits. An insertion
adds the same edge to both graphs, and a deletion absent from the
smaller graph can remove only a noncrossing edge from the larger one.

Consequently $c_{D'}(S)=c_{G'}(S)$, and the minimum values agree
since $D'\subseteq G'$. Every optimum of $D'$ is an optimum of $G'$.
Conversely, an optimum of $G'$ cannot cost more in $D'$ and so is
optimal there. Compute an integral maximum flow in $D'$ by the integral
max-flow min-cut theorem. It is a maximum flow in $G'$.

At $K=0$, read the rows of the $u$ distinct requested
terminals once. We may use this same enlarged subgraph for all requested
flows by Theorem~\ref{thm:certificate}. This proves the flow upper
bound of Theorem~\ref{thm:main}. The proof allows the requests to
depend on the preprocessing output.

\section{One Partition for Many Cuts}\label{sec:partition}

Write $r_x=r_x(S)$ for the number of neighbors of $x$ across $S$ in $G$.
Call $x$ high if $d_x\ge128k$. A shore $S$ is \emph{stable} if
\[
 r_x(S)\le 3d_x/4 \qquad\text{for every high vertex }x .
\]
Stability refers to the original graph and includes the terminals.
For an integer $b\ge k$ we seek a partition $\partn_b$
on which every stable shore of cost at most $b^2$ is a union of parts.
The singleton partition always works, but then every edge is external.

Write $\vol(U)=\sum_{x\in U}d_x$ and $M(A)=\sum_{xy\in A}\min\{d_x,d_y\}$
for vertex sets $U$ and edge sets $A$. Learning edges incident to a
small-volume set is inexpensive by direct row reads. For other edges
we will search from the endpoint of lower degree.

\begin{lemma}\label{lem:partition}
For $k\le b\le n$ and $m>0$ the ideal procedure below returns $\partn_b$
and a set $U_b$ of vertices made singletons.
Except with probability at most $n^{-6}$, all stable shores of cost
at most $b^2$ are unions of parts. If $J_b$ denotes the external edges
with both ends outside $U_b$, then unconditionally
\[
 \E[\vol(U_b)]=O(nb),\qquad \E[M(J_b)]=O(nb^2).
\]
Every vertex outside $U_b$ has degree at least $128b$.
\end{lemma}

\subsection{Grouping by a sampled neighbor}
Put $T=\lfloor m/(64b^2)\rfloor$.
A marked vertex is set aside as a singleton and never participates in later merges of this run. Marking itself reads no row. A class is a set of active vertices. Use fresh independent randomness in each run.

\begin{enumerate}
\item Sample a set $P$ by including vertices independently with probability $1/b$. Mark the vertices in $P$, those with $d_x<128b$, and any remaining vertex whose search for a neighbor in $P$ fails. Each survivor uses its returned neighbor as a label. Group equal labels.
\item Draw $T$ independent uniform edges with replacement. When the endpoints are active, merge their classes. Then simultaneously mark all active $x$ with $d_x>2|C(x)|$, where $C(x)$ is its current class.
\item Repeat the $T$ draws with fresh randomness. Let $a_x$ count neighbors of $x$ outside its class, including marked vertices. Estimate $a_x/d_x$ by independent uniform samples from the row. Simultaneously mark vertices whose estimates are at least $3/32$.
\end{enumerate}

For analysis, clip each estimate to the interval of radius $1/64$ around its true fraction. This defines an ideal run for every random seed. In particular, the last test marks all vertices with $a_x/d_x\ge1/8$ and marks only vertices with $a_x/d_x\ge1/16$. Section~\ref{sec:implementation} couples the implementation to all ideal runs.

\begin{lemma}\label{preserve}
For a fixed stable shore $S$ of cost at most $b^2$, with probability at least $7/8$ each output class is monochromatic.
\end{lemma}
\begin{proof}
Give each initially active vertex the provisional side of its label. Initially marked vertices keep their true sides. Do not change provisional sides later. Let $W$ denote the set of incorrectly assigned vertices and let $F$ denote the edges between different provisional sides. Conditional on receiving a label, a vertex has a uniform neighbor as label by symmetry (Lemma~\ref{lem:label}). Thus $\Pr(x\in W)\le r_x/d_x$ for $d_x>0$. Isolates are marked. Consequently
\[
 \E[\vol(W)]\le2c(S),\qquad
 \E[|F|]\le c(S)+\E[\vol(W)]\le3b^2.
\]
Since each error has degree at least $128b$, the probability of $|W|>4b$ is at most $1/256$. The chance that one of the $2T$ draws hits $F$ is at most $2T\E[|F|]/m\le3/32$. Outside these events all active classes share a provisional side within each class. For a wrongly labeled vertex still active before the last test, simplicity and stability give
\[
 a_x\ge d_x-r_x-|W|\ge d_x/4-4b\ge d_x/8.
\]
Indeed, any neighbor on its true side inside the class is also in $W$. The test removes every such vertex. The combined failure probability is below $1/8$.
\end{proof}

\begin{lemma}\label{charge}
Let $U$ denote the set of final marked vertices. Let $J$ denote the edges between distinct active classes just before the last test, and put $M(J)=\sum_{xy\in J}\min(d_x,d_y)$. Then
\[
 \E[\vol(U)]=O(nb),\qquad \E[M(J)]\le128nb^2.
\]
\end{lemma}
\begin{proof}
In one round assign each active edge a fixed nonnegative charge. Suppose a nonnegative potential initially equal to $\Phi$ drops by at least this charge whenever the edge causes a merge, and otherwise stays fixed on a draw with no merge. The expected total charge still between classes is at most $m\Phi/(T+1)$ conditional on the starting history. Indeed, after $i$ draws let $Z_i$ denote that total. It never increases, and the expected payment on the next draw is $Z_i/m$. Summing through a hypothetical $(T+1)$st draw proves the bound.

Write $U_0,U_1$ for the cumulative marks after steps 1 and 2. By the search failure estimate in Lemma~\ref{lem:label} we have
\[
 \E[\vol(U_0)]\le 2m/b+128nb+\sum_x d_x\big(e^{-d_x/(8b)}+(100n)^{-20}\big)\le134nb.
\]
In round one use unit charge and the class count, initially at most $|P|$. The expected number $\E[Z]$ of remaining active interclass edges is at most $64b^2\E[|P|]=64nb$. The sum of active outside degrees is at most $2Z+\vol(U_0)$. Each new mark has more than half its neighbors outside its class. Therefore $\vol(U_1)\le3\vol(U_0)+4Z$.

After the simultaneous marks, $\sum_C\max_{x\in C}d_x\le2n$ since each maximum is at most twice the corresponding class size before marking. Use this sum as the second potential. A merge along $xy$ drops it by at least $\min(d_x,d_y)$. This gives the claimed bound on $M(J)$, and $|J|\le M(J)/(128b)$. The last test implies $\vol(U)\le17\vol(U_1)+32|J|$. Taking expectations completes the proof.
\end{proof}

\subsection{Paying for one boundary}

A good run for one shore can fail on a different shore. Repeating the
entire algorithm and listing all the boundaries would charge an edge
even if its ends were separated just once.

\begin{proof}[Proof of Lemma~\ref{lem:partition}]
Perform $r_0=\lceil128\ln(100n)\rceil$ independent runs. Let $\rho(x,y)$
denote the fraction separating $x,y$, treating marks as distinct
singletons. Make vertices marked in at least $r_0/32$ runs singletons
and put them in $U_b$. On the remaining vertices join $x,y$ whenever
$\rho(x,y)<1/8$ and take connected components. These components and
the designated singletons form $\partn_b$.

For each pair separable by some stable shore of cost at most $b^2$,
fix one such shore before sampling. Lemma~\ref{preserve} gives separation
probability at least $7/8$ in each run. By Hoeffding's inequality, the
chance that any of these pairs has $\rho(x,y)\le1/2$ is at most
$n^2\exp(-2r_0(3/8)^2)<n^{-6}$. On the complementary event each component
edge agrees on every stable shore in the cost range. So does every
path. The number of witnesses depends only on the number of pairs.

Let $U^{(i)},J^{(i)}$ denote the sets of Lemma~\ref{charge} in run $i$.
Each edge of $J_b$ is separated at least $r_0/8$ times. Fewer than $r_0/16$
runs mark either endpoint. In every other separating run it lies in
$J^{(i)}$. Consequently
\[
 \vol(U_b)\le\frac{32}{r_0}\sum_i\vol(U^{(i)}),\qquad
 M(J_b)\le\frac{16}{r_0}\sum_i M(J^{(i)}).
\]
Taking expectations proves the bounds without conditioning on
preservation. Every vertex of degree below $128b$ is marked in all runs.
\end{proof}

\section{Keeping Enough Edges to Carry a Flow}\label{sec:repair}

The two graphs of Figure~\ref{fig:pair} agree on all degrees and
the boundary of the partition into the leaf and its complement.
To carry a flow we must learn more. Our first row samples bound
the original cost of any cheap shore in $H$. Up to that cost we
sample a decreasing fraction of each boundary. The partitions need
not refine one another.

\subsection{Three samples}

Read the degrees. When $m\le nk$, $k\ge n/256$ or $n$ is below a
sufficiently large absolute constant, read all rows and return $G$
and the singleton partition. Theorem~\ref{thm:certificate} then holds
with $F=\varnothing$. Otherwise use scales
\[
 b_0=16k,\qquad b=2^j b_0\quad(j=0,1,\ldots),\qquad
 p_b=b_0^2/b^2 ,
\]
ending with the first $b$ such that $b^2\ge nk$.
Thus $b_{\max}<2\sqrt{nk}<n$. Write $\ell$ for the number of scales.

\begin{algorithm}[t]
\caption{A partition and a subgraph independent of the terminals}
\label{alg:sample}
\begin{algorithmic}[1]
\Require Adjacency arrays and degrees, $m>nk$, $k<n/256$
\State In each row $x$ take a uniform sample of $\min\{d_x,128k\}$ positions.
\For{each scale $b$}
  \State Construct $\partn_b,U_b$ as in Lemma~\ref{lem:partition}.
  \State Sample external edges $E_b$ at rate at least $p_b$ by Lemma~\ref{lem:sample}.
\EndFor
\For{each vertex $x$}
  \State Set $q_x=\max_b d_{E_b}(x)$.
  \State Take a fresh uniform sample of $\min\{d_x,128(q_x+k)\}$ positions in row $x$.
\EndFor
\State \Return $\partn_{b_0}$ and the union $H$ of both row samples and all $E_b$.
\end{algorithmic}
\end{algorithm}

Algorithm~\ref{alg:sample} keeps each original edge at most once.
The first samples are independent uniform subsets of the rows.
For the boundary samples, assign each external edge once to a group
of positions. Conditional on all partitions, marked sets and sample sizes before dummy removal, take
independent uniform subsets within these groups, each containing
at least a $p_b$ fraction of its group. Groups may also contain
dummy positions. Section~\ref{sec:implementation} gives the precise
groups and sizes. In particular, we keep the entire first boundary.
We call the second sample in each row the additional sample.
Given the partitions and boundary samples, draw these additional
subsets independently and uniformly without replacement. Each size depends on how many sampled external edges meet the vertex,
even when their other endpoints supplied those edges.

Write $e_b(S)$ for the number of external edges of $\partn_b$ crossing
$S$ in the original graph and $i_b(x)$ for the number of neighbors
of $x$ in its own part.

\begin{lemma}\label{lem:events}
With probability at least $1-1/100$ in the ideal construction, the
following hold simultaneously.
\begin{enumerate}
\item If $c_H(S)<4n$, then $c(S)\le nk$ and fewer than $k$ high
vertices have $r_x(S)\ge0.7d_x$.
\item For every $b>b_0$ and every $S$ with $e_b(S)>b^2/4$, at least
$4n$ edges of $E_b$ cross $S$.
\item For every $x,b$ with $i_b(x)\ge d_x/4$, the additional sample
reads the whole row or finds at least $q_x+3k$ neighbors in its part.
\end{enumerate}
\end{lemma}
\begin{proof}
For independent counts from sampling without replacement with total
mean $\mu$, the chance their sum falls below $\mu/2$ is at most
$e^{-\mu/8}$. The exponential moments are bounded by those for
sampling with replacement~\cite{hoeffding}, so the usual multiplicative
lower tail applies.

For fixed $S$ the first row samples contain at most $2c_H(S)$ crossing
positions. Each position has inclusion probability at least $128k/n$.
If $c(S)>nk$, the mean is at least $256kc(S)/n>256k^2$.
If at least $k$ high vertices have crossing fraction at least $0.7$,
their rows alone have mean at least $0.7\cdot128k^2$. Either violation
gives mean above $80n$. The chance of fewer than $8n$ crossing
positions is at most $e^{-10n}$. Take a union bound over $2^n$ shores.

Conditional on the partitions, marked sets and boundary sample sizes before dummy removal, the number
of sampled crossings in the second assertion has mean at least
$p_be_b(S)>b_0^2/4=64k^2$. A union bound costs at most
$\ell 2^n e^{-8n}$. Finally condition on all partitions, marked sets and realized boundary samples.
For a partial additional row with $i_b(x)\ge d_x/4$, the expected
number of internal neighbors is at least $32(q_x+k)$, so the last
failure probability is at most $n\ell e^{-4k}$. The sum is less
than $1/100$ for sufficiently large $n$.
\end{proof}

\subsection{Moving vertices in the original graph}

Assume the events of Lemma~\ref{lem:events} and preservation in
Lemma~\ref{lem:partition} at every scale. The latter fails with
probability at most $\ell n^{-6}$. Fix $S$ with $c_H(S)<4n$.

Starting from $S$, move any high vertex with more than three quarters
of its original neighbors across the current shore, until stable.
Every move strictly decreases the original cost. No vertex can move
twice among the first $k$ moves. Just after its move its crossing
degree is below $d_x/4$, and each subsequent move changes this degree
by at most one by simplicity. Each of these first $k$ vertices would
therefore satisfy
\begin{equation}\label{eq:original}
 r_x(S)>3d_x/4-k>0.7d_x .
\end{equation}
Lemma~\ref{lem:events} precludes $k$ such vertices. Let $F$ denote
the fewer than $k$ vertices moved and put $S'=S\flip F$. We have
$c(S')\le c(S)\le nk$.
Choose the smallest scale $b$ with $c(S')\le b^2$.
Stability implies $e_b(S')=c(S')$.

\begin{lemma}\label{lem:first}
The chosen scale is $b_0$.
\end{lemma}
\begin{proof}
Suppose $b>b_0$. Then $e_b(S')=c(S')>b^2/4$. We have sampled many
crossings of $S'$, but the cut we must bound is $S$. Restore the
vertices in $F$ to their sides in $S$ in three groups.

\paragraph{Few internal neighbors.}
First restore all $x\in F$ with $i_b(x)<d_x/4$ in any order.
When restoring $x$, the number of external neighbors opposite its
restored side is greater than $0.7d_x-i_b(x)-k$ by~\eqref{eq:original},
since fewer than $k$ other vertices can differ from $S$.
The excess over half the external degree is greater than
\[
 0.7d_x-i_b(x)-k-\frac{d_x-i_b(x)}2
 =0.2d_x-\frac{i_b(x)}2-k>0.
\]
Each restoration strictly increases the external cut. Call the
resulting shore $T$. Since $e_b(T)>b^2/4$, Lemma~\ref{lem:events}
gives at least $4n$ crossings of $T$ in $E_b$.

\paragraph{Partial additional rows.}
Next restore all remaining vertices whose additional samples did
not read their whole rows. Let $A$ denote this group. The number of
crossings lost from $E_b$ is at most $\sum_{x\in A}q_x$.
Each $x\in A$ has at least $d_x/4$ internal neighbors. Its additional
sample contains at least $q_x+3k$ internal edges, of which fewer
than $k$ end in $F$. All the others now cross. Indeed their endpoints
agreed in $S'$ and only $x$ has changed sides. These edges are distinct
for different $x$ since their other endpoints lie outside $F$, and
none belongs to $E_b$. They cover all the losses. The current cut
therefore has at least $4n$ crossings in $H$.

\paragraph{Full additional rows.}
For each remaining $x$, all its incident edges belong to $H$.
After restoring it, more than $0.7d_x-k>d_x/2$ of these edges cross
by~\eqref{eq:original}. Each restoration increases the cut in $H$.
This gives $c_H(S)\ge4n$, a contradiction.
\end{proof}

\subsection{Each move improves the starting cut}

By Lemma~\ref{lem:first}, $S\flip F$ is a union of parts of
$\partn_{b_0}$. Fix any $H\subseteq D\subseteq G$ and $x\in F$.
If the additional sample read the whole row of $x$, its gain in $D$
at $S$ is $2r_x(S)-d_x>0.4d_x>k$ by~\eqref{eq:original}.

Otherwise $D$ contains at least $128(q_x+k)$ distinct edges at $x$
from that sample alone. At most $q_x$ neighbors are external since
$E_{b_0}$ contains the entire first boundary. Every internal neighbor
on the same side as $x$ in $S$ must also be in $F$, since they agree
in $S\flip F$. Thus at most $q_x+|F|$ incident edges in $D$ fail to
cross $S$. Subtracting twice this bound from the degree gives
\[
 c_D(S)-c_D(S\flip\{x\})\ge128(q_x+k)-2(q_x+|F|)>126k.
\]
The moved set depends only on $S$ and the moves in $G$. This proves
both properties of Theorem~\ref{thm:certificate} on the stated events.

\paragraph{Cost over all scales.}
The key to the query bound is to find successive distinct hits.
With $z>0$ hits in $M$ positions, finding $j\le z$ of them has
expected search cost bounded up to constants by
\[
 \sqrt M\sum_{i=0}^{j-1}(z-i)^{-1/2}\le 2j\sqrt{M/z}.
\]
The dependence on $j$ is linear. Including estimation,
Lemmas~\ref{lem:partition} and~\ref{lem:sample} give expected
boundary cost $O(p_bnb+n\log n)$ per scale. With $b$ doubling,
\[
 \sum_b p_bnb\le 2nb_0=32nk,\qquad
 \sum_x q_x\le 2\sum_b|E_b|.
\]
The additive terms sum to $O(n\log^2 n)=O(nk)$. Each retained
boundary edge costs at least one query, so the second inequality
bounds the expected cost of the additional rows by $O(nk)$ as well.
We impose a worst-case budget only after bounding these expectations.

\section{Learning the subgraph within the query bound}
\label{sec:implementation}

We implement the samples in Algorithm~\ref{alg:sample} and bound
the cost of learning all partitions. We count time in a model with classical writes and coherent reads
of logarithmic-bit words in random access memory (aka RAM).
We charge each such operation, elementary gate and graph query.
The search predicates below use only the graph oracle and tables frozen
for the duration of a search. Each predicate and its uncomputation take
polylogarithmic time apart from at most two graph queries. One query
writes a neighbor into a clean register, known tables determine
the phase change, and a second query erases the neighbor.
We use natural logarithms in the repetition counts.

\subsection{Search trials and partition labels}

Pad a domain to a power of two $M$ with unqualified positions.
At a power-of-two scale $L$, a trial either samples a uniform position
or draws $j$ uniformly from $\{0,\ldots,L-1\}$ and applies $j$ Grover
iterations to the uniform state, each alternative with probability
$1/2$. Verify the measured position and keep its answer on success.
One trial costs $O(L)$ predicate calls. Conditional on success the
answer is uniform among qualified positions by symmetry.

Write $\sin^2\theta=z/M$. When $0<z\le M/2$, the success probability
of the Grover alternative is~\cite{bbht}
\[
 \frac1L\sum_{j=0}^{L-1}\sin^2((2j+1)\theta)
 =\frac12-\frac{\sin(4L\theta)}{4L\sin(2\theta)}.
\]
This is at least $1/4$ for $L\ge2\sqrt{M/z}$ since
$\sin(2\theta)\ge\sqrt{2z/M}$. When $z>M/2$ the direct alternative
alone contributes more than $1/4$ to the mixed success probability.
Thus the trial succeeds with probability at least $1/8$ for
$L\ge2\sqrt{M/z}$. In the other direction, the inequality
$|\sin(i\theta)|\le i\sin\theta$ for positive integers $i$ bounds
the trial probability by $4L^2z/M$. It is at most $1/64$ when
$L\le\sqrt{M/z}/16$.

\begin{lemma}[Searching for a label]\label{lem:label}
For a vertex $x$ eligible to choose a label at scale $b$, the row
search uses $O(\sqrt b\log n)$ graph queries in the worst case.
Conditional on receiving a label, $x$ receives a uniform neighbor.
Averaging over the sample $P$ and the search, the probability of
failure for a vertex with $d_x\ge128b$ and $x\notin P$ is at most
\[
 \exp(-d_x/(8b))+(100n)^{-20}.
\]
\end{lemma}
\begin{proof}
Search the row of $x$ for a neighbor in $P$ using
$\lceil160\log(100n)\rceil$ independent trials at the first power of
two $L\ge4\sqrt b$. Stop at the first verified hit. On failure mark
$x$. Conditional on $P$ and success the hit is uniform among the
neighbors in $P$. The number of such neighbors has the binomial law
with parameters $d_x,1/b$, also conditional on $x\notin P$ since the
graph is simple. The success probability depends only on this count
and the padded length. Symmetry among all $d_x$ neighbors therefore
gives the claimed marginal law.

The probability of fewer than $d_x/(2b)$ hits is at most
$\exp(-d_x/(8b))$ by the multiplicative lower tail. Otherwise the
padded length is less than $2d_x$ and the trial probability is at
least $1/8$. This gives the second term. In particular the total
expected degree of vertices marked for label failure is $O(nb)$,
since $d_x\exp(-d_x/(8b))\le 8b/e$. Missed labels are accounted for
in the partition itself.
\end{proof}

\paragraph{Computing the partitions.}
Use degree prefix sums to draw an edge uniformly by reading one
of the $2m$ row positions. Each edge has exactly two positions.
A disjoint-set structure implements the two merging rounds, rebuilding
the active classes after simultaneous removals. Estimate each final
outside fraction from $\lceil65536\log(100n)\rceil$ independent row
samples. Hoeffding's inequality gives error greater than $1/64$ with
probability at most $2(100n)^{-32}$ per estimate. Coupling to the
clipped estimates of Lemma~\ref{lem:partition} thus costs only a
union bound.

There are $O(\log n)$ scales and $r_0=O(\log n)$ runs per scale.
Each round has $T=O(n)$ draws since $b^2\ge n$.
The largest $b$ is $O(\sqrt{nk})$, including the case of a single
scale since $k\le n$. Altogether these operations take
\[
 O\bigl(n(nk)^{1/4}\log^3(100n)\bigr)=O(nk)
\]
graph queries and $\OO(nk)$ time. The equality follows from
$(nk)^{1/4}/k\le n^{-1/8}$ since $k\ge\sqrt n$.

It remains to compute the components on $V\setminus U_b$ using the
stored class labels. The separation frequency of a pair can be
evaluated in $O(r_0)$ word operations without querying the graph.
Use Bor\r uvka phases, freezing the membership table and the vertex
list of each current component for the phase. For each component
$C$ search its $|C|n$ ordered pairs for an eligible edge to a
different component outside $U_b$. Use the preceding trials with
$L$ the first power of two at least twice the square root of the
padded length and $\lceil160\log(100n)\rceil$ repetitions. Verify the
answers and merge all reported edges simultaneously. In a true
component still split into several pieces each piece finds a neighbor
except on search error. A successful phase at least halves the number
of pieces there. Thus $\lceil\log_2 n\rceil$ phases suffice, with
failure probability per search at most $(100n)^{-20}$. Since
$\sum_C\sqrt{n|C|}\le n^{3/2}$ per phase, computing all the
$\partn_b$ takes $\OO(n^{3/2})$ additional time.

\subsection{Sampling a fraction of the boundary}

\paragraph{Estimating the number of hits.}
For $z$ unknown, try $L=1,2,4,\ldots,L_{\max}$ through the first
power of two at least $2\sqrt M$. At each scale estimate the mixed
trial probability using $\lceil16384\log(100n)\rceil$ independent
trials. Use the first scale with empirical probability at least
$1/16$, returning $Z=\min\{M,\lceil16M/L^2\rceil\}$. If there is
none, return zero. This takes $O(\sqrt M\log n)$ predicate calls by
the geometric sum. The chance of error greater than $1/32$ in each
empirical rate is at most $2(100n)^{-32}$. Verification ensures
$Z=0$ when $z=0$. If $z>0$ and all the rates are accurate, a scale
is selected and satisfies
\[
 \sqrt{M/z}/16<L\le4\sqrt{M/z},\qquad z\le Z\le4097z.
\]

\paragraph{Drawing distinct hits.}
For a requested fraction $0<p\le1$, use fresh randomness to find
$\lceil pZ\rceil$ distinct hits or stop at exhaustion. Exclude
previously found positions by a binary trie storing their indices.
Classical insertion allocates $O(\log(2M))$ words per position.
A reversible traversal followed by uncomputation tests membership
without initializing a table of length $M$.

For each new hit start at $L=1$ and double as above. At each scale
try up to 16 independent trials, stopping at the first verified
success. Repeat the last group of 16 trials at $L_{\max}$ an
additional $\lceil20\log(100n)\rceil$ times before declaring exhaustion.
If $u>0$ hits remain, every group from the first scale at least
$2\sqrt{M/u}$ fails with probability at most
$\eta=(7/8)^{16}<1/8$. Premature termination has probability at most
$\eta^{\lceil20\log(100n)\rceil}$ per search. The expected work to
the threshold is $O(\sqrt{M/u})$ predicate calls, and the remaining
expectation is bounded by this order times
$\sum_{i\ge0}(2\eta)^i$. At exhaustion the search costs
$O(\sqrt M\log n)$ calls.

For the analysis, replace a bad count estimate by $z$ and complete
any prematurely failed search by a uniform remaining hit. This
defines the ideal sampling process. Conditional on the count used,
the sample has size $j=\min\{z,\lceil pZ\rceil\}$ and is uniform
without replacement. Indeed each successive hit is uniform among
the remaining ones, even for a mixture of iteration counts and
restarts. Every hit has inclusion probability at least $p$. For
$z>0$ the expected search cost uses the bound
\[
 \sum_{i=0}^{j-1}\frac1{\sqrt{z-i}}
 \le 2(\sqrt z-\sqrt{z-j})\le\frac{2j}{\sqrt z}.
\]
The first inequality integrates $x^{-1/2}$ from $z-j$ to $z$.
Since $j\le4097pz+1$, including estimation and a possible empty
search gives $O(p\sqrt{Mz}+\sqrt M\log n)$ expected predicate calls,
also valid for $z=0$. The ideal process agrees with the actual one
up to the first failed estimate or premature stop. Its sampling law
does not condition on the later success of the searches.

\begin{lemma}[Sampling the boundary]\label{lem:sample}
Fix the partition $\partn_b$ and the marked singletons $U_b$.
One can place the external edges, one copy each, in disjoint strata
that may also contain dummy items. In the ideal process, conditional
on the sample sizes before dropping dummies, each stratum supplies an independent uniform
subset. The fraction sampled from every nonempty stratum is at least
$p_b$. Discard the sampled dummy items to obtain $E_b$.
In particular $E_{b_0}$ contains all external edges at scale $b_0$.
In the ideal process the expected
number of graph queries, conditional on the partition data, is
\[
 O\left(p_b\vol(U_b)+p_b\sqrt{nM(J_b)}+n\log n\right).
\]
The expected sample size under the same conditioning is at most
$p_b\vol(U_b)+4097p_b|J_b|+2n$.
\end{lemma}
\begin{proof}
Orient an external edge incident to $U_b$ from a marked endpoint,
breaking ties by vertex label. Orient each edge of $J_b$ from the
endpoint with smaller $(d_x,x)$ in lexicographic order. Thus one
source position represents each external edge. All choices of
orientation are fixed before sampling.

For each $x\in U_b$ take a uniform subset of $\lceil p_b d_x\rceil$
positions in its row, retaining positions assigned to $x$ by the
orientation. This uses at most $p_b\vol(U_b)+n$ queries.
The stratum for this row consists of all its positions, with
unassigned positions treated as dummy items.
Thus each assigned position has inclusion probability at least $p_b$.

For $x\notin U_b$ group rows by $D\le d_x<2D$ for powers of two $D$.
In a nonempty bucket with $N_D$ rows allocate $2D$ positions to each
row and pad the joint domain to a power of two $M_D<4DN_D$.
The qualified positions in this bucket constitute one stratum.
They are the source positions of edges in $J_b$, determined by the
returned neighbor, the degrees and the partition. Invalid positions
do not qualify. Write $z_D$ for their unknown count.
Estimate this count and draw distinct hits as above with $p=p_b$,
keeping the original endpoints at verification. The sample size
is at most $4097p_b z_D+1$. All draws use independent randomness
between rows of $U_b$ and between buckets. Conditional on the counts
used, the number of sampled crossings of any fixed shore is a sum
of independent hypergeometric variables. In a marked row only
assigned crossing positions are successes in this count.
Consequently the conditional mean for a shore $S$ is at least
$p_b$ times the number of external edges crossing $S$, even when
some edges have both endpoints in $U_b$.

By the choice of orientations,
\[
 \sum_D Dz_D\le M(J_b),\qquad
 \sum_D\sqrt{M_Dz_D}
 \le 2\sqrt{\Bigl(\sum_D N_D\Bigr)\Bigl(\sum_D Dz_D\Bigr)}
 \le2\sqrt{nM(J_b)}.
\]
Likewise $\sum_D\sqrt{M_D}\le2\sqrt{n\sum_D D}<3n$, since
$\sum_D D<2n$. Summing the search estimates over the buckets and
adding the row costs proves both bounds.
\end{proof}

\subsection{The budget for all scales}

By Lemma~\ref{lem:partition} the expected marked volume is $O(nb)$
and $\E[M(J_b)]=O(nb^2)$. Also $\E[|J_b|]=O(nb)$ since the endpoints
outside $U_b$ have degree at least $128b$. Jensen's inequality and
Lemma~\ref{lem:sample} give
\[
 \E[\text{boundary queries at scale }b]=O(p_bnb+n\log n),
 \qquad \E[|E_b|]=O(p_bnb+n).
\]
As $b$ doubles, $p_b=b_0^2/b^2$ and $b_0=16k$ give
$\sum_b p_bnb\le 2nb_0=32nk$. The additive cost over all scales
is $O(n\log^2 n)=O(nk)$. The initial row samples use at most $128nk$
queries. For the additional rows use
\[
 \sum_x\min\{d_x,128(q_x+k)\}
 \le128\Bigl(nk+2\sum_b |E_b|\Bigr),
\]
since the maximum sampled degree at a vertex is at most the sum of
its sampled degrees. Thus the expected cost of all rows and
boundaries together is $O(nk)$.

For each row sample without replacement, a partial Fisher--Yates
shuffle need only store positions changed by earlier swaps.
A dictionary initialized empty permits polylogarithmic time per
sampled position. Sort the resulting edge lists to remove duplicates
and compute all needed degrees. This takes polylogarithmic overhead
per reported edge. Generate each uniform integer by rejection from
the next power-of-two range. Capping each request at
$\lceil256\log(100n)\rceil$ attempts has inverse-polynomial failure
probability even after a union bound over the requests. The search
trials themselves use powers of two.

\paragraph{Worst-case stopping and errors.}
Use a fixed sufficiently large multiple of $nk$ as the budget for all
row samples and boundary searches combined. Count a trial of scale
$L$ at its full $O(L)$ allowance even when some positions are
invalid. The expectation estimates used these same allowances.
By Markov's inequality the ideal process exceeds the cap with
probability at most $1/100$. Abort at the cap on every execution.
Each retained edge requires an explicit verification or row read,
so the output also has size $O(nk)$.

To compare the ideal process with the implementation, use common
randomness until the first failed estimate, incorrect component
search, premature exhaustion or random-integer abort. For example,
there are $O(n^2\log n)$ nonempty hit searches since each success
consumes one of at most $2m$ slots at its scale. There are only
$O(\log^3 n)$ bucket rate estimates, $O(n\log^2 n)$ component
searches and $O(n\log^2 n)$ row fraction estimates. Together the
displayed error bounds cost at most $1/100$ for sufficiently large
$n$. The estimates of boundary cost average over the ideal
partitions, including those on which a shore fails to survive.
In particular the budget test is imposed \emph{after} analyzing the
sampling events. Conditioning on passing that test could change the
sampling law.

These errors and the failure probabilities for the partitions and
the cut repair sum to less than $1/10$. The preliminary procedures
have deterministic query bounds, and the subsequent cap gives
$O(nk)$ graph queries and $\OO(nk)$ total time, including erroneous
paths. When $m\le nk$, for bounded $n$, or when $k\ge n/256$, we
can use $G$ and the singleton partition by reading all rows.
This takes $O(n+\min\{m,nk\})$ queries in these cases and completes
the proof of Theorem~\ref{thm:certificate}.

\subsection{Time for a tree and an integral flow}\label{sec:time}

At $K=0$ the same algorithm permits either output in
$n^{3/2+o(1)}$ time, including preprocessing.

\paragraph{A tree on the original vertices.}
For the unmodified graph construct a Gomory--Hu tree of $J$.
Process its edges in nonincreasing order of weight. Contract an edge
if at least one endpoint cluster contains no original vertex.
Such a cluster has no incident previously skipped edge, since skipping
required both clusters to contain original vertices. Thus the contracted
edge is a heaviest edge at that cluster. Every path between original
vertices using the edge also uses another edge at this cluster of no
greater weight. The path minimum is unchanged.

No two original vertices coalesce, and at termination each cluster
contains one. Indeed, every surviving edge has original vertices at
both endpoints. Its split on $V$ is the projection of its old split.
By~\eqref{eq:dominate} the cost in $G$ is at most the tree weight
and by the preserved path minimum it is at least that weight.
This proves the fundamental-cut property, including for zero weights.

\paragraph{Running time for the tree.}
Apply the deterministic weighted Gomory--Hu algorithm of
\cite[Theorem 1.1]{gh} to the explicit star graph $J$
of Section~\ref{sec:stars}. Process connected components separately
and connect their trees by edges of weight zero. In each component
the positive integer weights are at most its vertex count, since
all internal neighbors contributing to a spoke also have positive
spokes to its center. Check the weight bound in each component
before invoking the algorithm and abort if it fails. This scan
also bounds the running time after an erroneous acquisition. The graph has at most $2n$ vertices and
$O(n^{3/2})$ edges. Thus this step takes $n^{3/2+o(1)}$ time.
Sorting and disjoint sets implement the contractions of
the preceding paragraph within the same bound.

\paragraph{A fixed pair.}
After completing the terminal rows as in Section~\ref{sec:flows},
replace each undirected edge by two opposite unit arcs. Write $A$
for the number of these arcs. If $A=0$, return zero flow. Otherwise
drop isolated nonterminals and add a return arc from $t$ to $s$
of capacity $\min\{n,A\}$, subdividing it once
if necessary to avoid parallel arcs. Use the deterministic exact
minimum-cost flow algorithm of~\cite[Theorem 1.1]{mcf} with zero
demands. The following choice of costs ensures that even an algorithm
returning an arbitrary optimal circulation gives an integral one
with high probability.

Give the $A$ ordinary arcs independent uniform integer costs in
$\{1,\ldots,Z\}$, where $Z$ is a power of two in $[100A,200A)$.
Give the return arc cost $-(AZ+1)$, placing this cost on just one
segment if subdivided. The circulation polytope has integral
vertices by total unimodularity. Among these vertices, the return
coefficient forces maximum return flow, since one additional unit
outweighs all ordinary costs. The return capacity suffices since at most
$\min\{n-1,A\}$ ordinary arcs leave $s$.

Among integral circulations of maximum return flow, the set of
ordinary arcs used determines the circulation. Fix all costs except
that of one ordinary arc. There is at most one value of this cost
at which the best set containing it ties the best set omitting it.
Two distinct minimizing vertices would force such a tie at an arc
where they differ. The union bound gives probability at most
$A/Z\le1/100$ of a nonunique optimum. Otherwise the entire optimal
face is a single integral point. Check integrality and conservation,
remove the return arc and cancel opposing uses. A residual search
on the explicit graph verifies maximality. Abort on a failed check.
The extra error fits within the bounded-error guarantee. The network
has $O(n^{3/2})$ arcs and polynomially bounded integer costs and
capacities, giving $n^{3/2+o(1)}$ total time for one integral flow.

\section{What a value and a flow reveal}\label{sec:lower}

The three lower bounds use the same choice between two matchings on
four vertices. For one prescribed value we have to distinguish two
nearby counts of these choices. For a flow, saturation at the source
reveals the choices themselves. With updates we can force a minimum
cut to test any one of them.

\subsection{Switches and the query bound}

Take ordered pairs of vertices $(a_i,c_i)$ on the left and $(b_j,d_j)$
on the right. The bit $X_{ij}$ chooses two edges,
\[
\begin{array}{c|cc}
 X_{ij} & \text{first edge} & \text{second edge}\\ \hline
 0 & a_i d_j & c_i b_j\\
 1 & a_i b_j & c_i d_j .
\end{array}
\]
We call this choice a switch. Give consecutive labels to the members
of each pair, with all left pairs before all right pairs. Each row of
a left vertex has one neighbor in each right pair, and conversely.
Thus the position of each switch in a sorted row is fixed. In the
constructions of this section the extra neighbors also have fixed positions.

All degrees are independent of the bits. Given a row and a position,
we can compute the corresponding bit index, query that bit into an
ancilla, add the selected label to the answer register by exclusive
or, and erase the ancilla with a second bit query. For fixed entries,
degrees and invalid positions, use an arbitrary bit index and ignore
its value. Uncomputing the indices gives a simulation in superposition
with at most two bit queries per graph query.

We give the form of the adversary argument~\cite{amb} needed here.
It also covers an algorithm that recovers each bit with bounded error
but need not recover all bits correctly on the same run.

\begin{lemma}\label{lem:bit-relation}
Let $\mathcal X,\mathcal Y$ denote two disjoint sets of bit strings.
Suppose a nonempty relation $\mathcal R\subseteq\mathcal X\times\mathcal Y$
has degrees $a$ on $\mathcal X$ and $b$ on $\mathcal Y$, and related
strings differ in exactly one coordinate. If for each related pair a
measurement on the final state distinguishes its two inputs with
probability at least $2/3$ on each, the algorithm uses
$\Omega(\sqrt{ab})$ bit queries.
\end{lemma}

\begin{proof}
Keep a purification of the computation, including intermediate
measurement outcomes, and pad to the worst-case query count. Let
$W$ denote the sum over $\mathcal R$ of the real parts of the inner products
of the two states. Initially $W=|\mathcal R|$. For a related pair, the event
that its distinguishing measurement selects the first input has
probabilities $p\ge2/3$ and $q\le1/3$, respectively.
By Cauchy--Schwarz on the two outcomes the final absolute inner
product is at most
$\sqrt{pq}+\sqrt{(1-p)(1-q)}\le 2\sqrt{2}/3$.

Write $u_{x,i}$ for the norm of the part of the state querying
coordinate $i$ on input $x$ just before a query. A pair $x,y$
differing at $i$ contributes a change of magnitude at most
$2u_{x,i}u_{y,i}$. For a fixed input each coordinate occurs on at
most one incident relation edge. Since $\sum_i u_{x,i}^2\le1$,
Cauchy--Schwarz bounds the change of $W$ by
$2\sqrt{|\mathcal X||\mathcal Y|}=2|\mathcal R|/\sqrt{ab}$.
Operations independent of the input preserve $W$. The required
decrease proves the bound.
\end{proof}

In particular, take the two parity classes of $\ell$ bits and relate
strings at Hamming distance one. Both degrees are $\ell$. Reading the
output for the differing bit supplies the distinguishing measurement,
so even marginal success probability $2/3$ for every bit requires
$\Omega(\ell)$ queries.

\subsection{One prescribed value}

We reproduce the switch construction for a prescribed cut
from~\cite{cut}. Put $q=\lfloor n/4\rfloor$ and take $q$ pairs on
each side. Make each of $A=\{a_i\}$, $B=\{b_j\}$, $C=\{c_i\}$ and
$D=\{d_j\}$ a clique. Add the $q^2$ switches. This core has $4q$
vertices and $4\binom q2+2q^2=4q^2-2q$ edges. Attach the remaining
vertices as leaves at $a_1$, using the largest labels. In a minimum
$a_1$--$c_1$ cut all these leaves stay with $a_1$.

Put $p=\lfloor q/4\rfloor$ and promise that the number $w$ of one
bits is $p$ or $p+1$. For sufficiently large $q$, the shore with
core $A\cup D$ costs $2w<q-1$. Splitting any clique costs at least
$q-1$ in clique edges alone. Keeping the cliques intact, the other
possible cores of an $a_1$--$c_1$ shore are $A$, $A\cup B$ and
$A\cup B\cup D$, of costs $q^2$, $2(q^2-w)$ and $q^2$, respectively.
Hence $\lambda_{a_1c_1}=2w$.

Relating the two layers by changing a zero to a one gives degrees
$q^2-p$ and $p+1$. Lemma~\ref{lem:bit-relation} gives
$\Omega(\sqrt{(q^2-p)(p+1)})=\Omega(n^{3/2})$ queries. A cut tree
returns this value. So does any maximum flow for this pair, by taking
its net outflow at $a_1$. We can include the pair in any longer list
of requests with common sink $c_1$.

\subsection{Several flows with the same sink}

Now put $q=\lfloor(n-1)/4\rfloor$. Take $q$ pairs on each side with
the $q^2$ switches and no clique edges. Join a new sink $t$ to all
$2q$ vertices on the right. Give $t$ a label after the pairs and
leave any unused vertices isolated. The graph has $2q^2+2q$ edges.

For each $i$, the $q$ neighbors of $a_i$ give $q$ edge-disjoint
two-edge paths to $t$. The cut isolating $a_i$ has cost $q$, so
every maximum flow sends one unit out of $a_i$ along each incident
edge. This holds for fractional flows since each edge contributes at
most one to the net outflow. Thus the explicit flow reveals the entire
row $(X_{ij})_{j=1}^q$, although its value is independent of that row.

Request flows from $a_1,\ldots,a_{\min(r,q)}$ to $t$. If needed,
extend the list to $r$ requests with the same sink. The sources can
be distinct up to $r=n-1$, and the last request may repeat when $r=n$.
Fix all bits outside the requested rows. Recovering the
$q\min(r,q)=\Theta(nr)$ remaining bits costs $\Omega(nr)$ queries
by Lemma~\ref{lem:bit-relation}. Together with the one-pair bound,
this proves the worst-case list bound. For an arbitrary fixed
request graph we use Section~\ref{sec:density}.

\paragraph{Reusable preprocessing.}
Suppose $P$ graph queries produce a classical record, and at most $Q$
further queries suffice to answer any one flow request given that
record. Require success probability $2/3$ for each fixed request,
averaged over preprocessing and the computation of its answer.
Run preprocessing once, copy the record, and answer the $q$ requests
from all $a_i$ to $t$, each on its own copy with fresh randomness.
For any two bit matrices differing at $(i,j)$, the output for $a_i$
distinguishes them by testing which member of $(b_j,d_j)$ receives a
unit from $a_i$. The marginal guarantee suffices for this measurement.
The $q^2$-bit instance therefore gives
\[
 P+qQ=\Omega(q^2).
\]
In particular $P=o(n^2)$ requires $Q=\Omega(n)$. The two terminal
rows in the upper bound attain this order of additional queries.

\subsection{One fixed pair after insertions}

The empty batch gives the $\Omega(n^{3/2})$ term of
Theorem~\ref{thm:updates}. Suppose $32\le K\le n$ and put
$d=\lfloor K/32\rfloor$. Reserve two isolated terminals $s,t$ and
$14d-4$ isolated intermediate vertices. On the remaining vertices
place
\[
 h=\left\lfloor\frac{n-14d+2}{4d}\right\rfloor
\]
disjoint blocks, leaving the unused vertices isolated. Each block
has $d$ pairs on each side with $d^2$ independent switches. Each
vertex in a block has degree $d$. Since $d\le n/32$, we have
$h=\Theta(n/d)$, so the graph encodes $hd^2=\Theta(nK)$ bits.

To read one bit choose $u=a_i$ and $v=b_j$ in the corresponding
block. Insert $d+1$ paths of length two from $s$ to each of $u,v$,
and three paths of length two from $t$ to each of the other $4d-2$
vertices in the block. Give each path its own intermediate vertex.
This uses $2(d+1)+3(4d-2)=14d-4$ intermediates and $28d-8\le K$
insertions. All these edges are absent for every setting of the
bits. The same reserved vertices can serve a different batch since
each batch starts with the original graph.

Minimizing over the side of a path's intermediate vertex contributes
one if its endpoints are separated and zero otherwise. Both $u$ and
$v$ must lie with $s$, since moving either to that side saves $d+1$
and adds at most $d$ block crossings. If any other vertices of the
block lie with $s$, move all of them together to the side of $t$.
Each moved vertex saves three and can add only the two crossings to
$u,v$. The other blocks can stay intact. Consequently the updated
value is
\[
 2d-2\cdot\one_{\{uv\in E\}}=2d-2X_{ij}.
\]
Evaluating these batches on the classical output reads every bit
without any further graph query. Lemma~\ref{lem:bit-relation} gives
$\Omega(nK)$ queries. For $K<32$ the one-pair bound already suffices.
Taking the larger of the two bounds completes the proof of
Theorem~\ref{thm:updates}.

\section{Prescribed requests and the edge count}\label{sec:density}

We prove Theorem~\ref{thm:density} and the bound for a public cap $M$.
Throughout, $R$ is nonempty and fixed before the input is chosen. Set
$\delta=10^{-8}$. When $h\ge\delta n^2$, we have
$(h/n)^{3/2}=\Theta(n^{3/2})$. When $n/8\le h<\delta n^2$,
we have $m=\Theta(n^2)$, so taking the minimum with $m$ changes
$nu+(h/n)^{3/2}$ by at most a constant factor. At $m=0$ or $h=0$
we can construct the entire input graph without queries.

\subsection{Two query bounds}

\begin{lemma}\label{lem:list}
All hits in a domain of length $D$ with a known upper bound $z$
on their number can be listed with error at most $1/10$ in
$O(\sqrt{Dz})$ worst-case predicate queries.
\end{lemma}
\begin{proof}
Skip empty domains and zero bounds, and read the domain if $z\ge D$.
Otherwise use the doubling search of Section~\ref{sec:implementation},
excluding earlier hits. In an uncapped process repeat the last group
of trials indefinitely until success. With $j>0$ hits left, the
geometric tail there gives expected cost $O(\sqrt{D/j})$ to the next
hit. Thus the expected cost up to the last actual hit is
$O(\sqrt{Dz})$, with cost zero if there are no hits. Stop on a fixed
budget of ten times an upper bound on this expectation and return
all verified hits. Markov's inequality applies to the time of the
last hit. There is no need to recognize exhaustion.
\end{proof}

\begin{lemma}\label{lem:multi}
On a finite input set $\mathcal X$, let a symmetric relation of
degree $d>0$ join inputs with disjoint sets of valid outputs.
Let $l(X,i)$ count neighbors of $X$ differing at oracle address $i$.
If $l(X,i)l(Y,i)\le P$ at every changed address of each related
pair, then $\Omega(d/\sqrt P)$ queries are necessary.
\end{lemma}
\begin{proof}
Use the progress sum of Lemma~\ref{lem:bit-relation} over ordered
related pairs. Testing validity for one of the inputs distinguishes
the pair. Hence the required decrease is $\Omega(|\mathcal X|d)$.
At a changed address $i$ the two answer unitaries differ in norm
by at most two, for any answer alphabet. If $v_{X,i}$ is the norm
of the query component there, charge the change at most
\[
 2v_{X,i}v_{Y,i}\le\sqrt P\left(
 \frac{v_{X,i}^2}{l(X,i)}+\frac{v_{Y,i}^2}{l(Y,i)}\right).
\]
Summing cancels each multiplicity and costs at most
$2|\mathcal X|\sqrt P$ per query.
\end{proof}

\subsection{Fewer edges than vertices}

The $2\nu$ endpoints of a maximum matching in $R$ cover the requests.
Use Lemma~\ref{lem:list} to find the ones of positive input degree,
with bound $2m$. Read their entire connected components by
breadth-first search, visiting each vertex once. There are at most
$2m$ nonisolates and $2m$ row entries. Every request omitted by
this exploration has an isolated endpoint or disconnected endpoints
and admits the zero flow. This costs $O(m+\sqrt{m\nu})$ queries.

For $m\le\nu/2$, place exactly $m$ edges among the $\nu$ disjoint
requests and no other edges. Their values recover the weight-$m$
bit string. Each graph query can be simulated with two bit queries,
including degree queries. Swapping a one and a zero gives relation
degree $m(\nu-m)$ and multiplicity product $m(\nu-m)$, proving
$\Omega(\sqrt{m\nu})$ by Lemma~\ref{lem:multi}.

For the linear term fix one requested pair. For $m\ge6$ use
$L=\lfloor(m-2)/2\rfloor$ layers of two vertices. Insert one switch
between each consecutive pair of layers and connect the source to
both first vertices and both last vertices to the sink. This uses
$2L+2$ vertices and as many edges. For odd $m$ add a disjoint edge,
possible since $n\ge m+1$. Two units can be sent, so every maximum
flow saturates every interface of capacity two. This reveals
$L-1=\Omega(m)$ bits, even for fractional flows, and
Lemma~\ref{lem:bit-relation} applies. For $1\le m<6$, place all
edges away from both terminals or include the requested edge as an
isolated component, giving different values. For $m>\nu/2$ the linear
term also bounds the square-root term up to a constant.

\subsection{At least \texorpdfstring{$n$}{n} edges and a constant fraction of missing pairs}
\label{sec:middle}

For $m\ge n$ and $h\ge\delta n^2$, either read all degrees and rows
or apply Theorem~\ref{thm:certificate} with $K=0$ and complete the
$u$ rows. For the lower bounds reserve at most
$N=\lfloor\delta n/8\rfloor$ vertices for each construction.
Add the required number of fixed edges inside a disjoint set of
$n-N$ vertices, since $\binom{n-N}2\ge\binom n2-Nn\ge m$.
Other requests may touch this set. Decoding uses only selected
requests in the construction.

\paragraph{One prescribed pair.}
We use the idea of forcing flow through successive layers
from~\cite[Lemma 1.8]{kk}. Put
\[
 d=\min\{\lfloor\sqrt N/8\rfloor,\lfloor m/N\rfloor\},
 \qquad L=\lfloor N/(8d)\rfloor .
\]
Form $L$ layers of $2d$ vertices each, grouped in $d$ pairs.
Each consecutive pair of layers contributes a $d$-by-$d$ array
of independent switches. Every vertex has degree $d$ toward each
adjacent layer. Give each first-layer vertex $d$ private two-edge
paths from the source and each last-layer vertex $d$ private
two-edge paths to the sink, all with different intermediates.
The vertex and edge counts satisfy
\[
 2+2dL+4d^2\le N,\qquad 2d^2(L-1)+8d^2\le m .
\]
Sending one unit forward on every construction edge is feasible.
Each prefix cut between layers has capacity $2d^2$, so every maximum
flow saturates all these cuts. Its support recovers $(L-1)d^2$
independent bits. This costs $\Omega(Nd)=\Omega(\min\{m,n^{3/2}\})$
queries. In sorted rows assign consecutive available labels to each
layer in order and put intermediates outside the layer intervals.
The two prescribed labels may occupy gaps since neither terminal is
adjacent to a layer vertex.

\paragraph{Many endpoints in an arbitrary request graph.}
Bipartition a spanning forest on the $u$ nonisolated vertices of $R$.
At least $\lceil u/2\rceil$ vertices lie on one side, each with a
requested partner across the bipartition. For $u\ge5$ put
\[
 a=\min\{\lfloor u/5\rfloor,\lfloor N/8\rfloor,\lfloor m/N\rfloor\},
 \qquad b=\lfloor N/8\rfloor .
\]
Choose $2a$ vertices on the larger side and pair them consecutively
in increasing label order. Designate one source in each such pair.
Choose one requested partner per source on the other side, allowing
repeated partners. Take $2b$ more vertices avoiding these vertices
and partners and pair them in increasing order. Insert an independent
switch between each left and right pair. Join every distinct partner
to all $2b$ right vertices. This uses at most $3a+2b\le N$ vertices
and $4ab\le m$ edges.

Each source has $b$ two-edge paths to its partner through its $b$
neighbors. Its flow therefore reveals all its neighbors, after
reversing the flow if needed. This recovers $ab$ bits. Even in a
sorted right row, each interval spanned by a left pair contains one
variable neighbor and a fixed list of partners. The intervals are
disjoint and their row lengths are fixed, so every slot depends on
at most one bit. The lower bound is $\Omega(ab)=\Omega(\min\{nu,m\})$.
For $u<5$ the single pair suffices. The larger of the two bounds gives
$\Omega(\min\{m,n^{3/2}+nu\})$.

\paragraph{An upper bound on the edge count.}
The sparse algorithm works with $M$ replacing $m$ for $M<n$,
and the two general algorithms give the claimed minimum for $M\ge n$.
For the lower bound take $m=M$ in the sparse range and
$m=\min\{M,\lfloor n^2/4\rfloor\}$ otherwise. This also finishes
Theorem~\ref{thm:main} by taking $M=\binom n2$.

\section{Recovering flows through a dense core}\label{sec:core}

Suppose $n/8\le h<\delta n^2$. Put $B=\lceil100h/n\rceil$, so
$13\le B\le10^{-6}n+1$. Read all degrees and all $u$ requested
endpoint rows. Let $C$ denote the core of vertices missing at most
$n/40$ neighbors. At most $80h/n\le B$ vertices lie outside $C$.
Every core vertex has at least $n-1-n/40-B\ge0.95n$ core neighbors.
Let $L$ consist of vertices of degree at most $4B$ and put
$P=V\setminus(C\cup L)$. In particular $L\cap C=\varnothing$.

For a given request only its two endpoints $s,t$ are terminals.
Contract all nonterminals outside $L$ into a vertex $o$, suppress
loops and keep all parallel edges with their original labels.
Write $G_{st}$ for the result. Contraction restricts the cuts, so
$\lambda_{st}(G)\le\lambda_{st}(G_{st})$. We learn a subgraph of
$G_{st}$ with the same minimum value and lift an integral optimum
back to $G$. The same learned edges serve all requests.

\subsection{A simple graph for the low-degree rows}

\begin{lemma}\label{lem:virtual}
Given the degrees and endpoint rows, $O(B^{3/2})$ queries suffice to
retain $O(B^{3/2})$ original edges incident to $L$ such that, with
probability at least $9/10$, the retained edges and endpoint rows
after contraction form a subgraph $D_{st}$ of $G_{st}$ satisfying
$\lambda_{st}(D_{st})=\lambda_{st}(G_{st})$ for every request.
\end{lemma}
\begin{proof}
Applying the certificate to $G_{st}$ directly would require handling
parallel edges and indexing the row of $o$. We instead construct
an auxiliary simple graph $A$. Number $L$ from $0$ to $|L|-1$.
Make two copies $x^0,x^1$ of every $x\in L$ and two cliques
$Y^0,Y^1$ of size $M=8B$ indexed modulo $M$. Copy each edge within
$L$ into both layers. For each $x\in L$ and $0\le j<M$ put
$i=(j+x)\bmod M$ and add the following edges.
\[
\begin{array}{ll}
\text{Row position } j \text{ of } x \text{ leads outside } L
  & x^0Y^0_j,\quad x^1Y^1_i\\
\text{Position } j \text{ is internal or invalid}
  & Y^0_jY^1_i .
\end{array}
\]
Positions start at zero. Call the first type of edge an exit.
The pair $(j,i)$ determines $x$ uniquely, so the second type creates
no parallel edges. Each copied row uses its original positions.
Each clique row has $M-1$ internal entries followed by one entry for
each $x\in L$. In the row of $Y^1_i$ recover $j=(i-x)\bmod M$.
Thus all degrees are known and every query can be simulated coherently
by querying and erasing at most one original row entry.

Apply Theorem~\ref{thm:certificate} to $A$ with $K=0$ and
$N=2M+2|L|$ vertices. From its subgraph retain the original edges
represented within copy zero and by copy-zero exits. One query at
position $j$ of $x$ recovers the original outside endpoint of an
exit $x^0Y^0_j$. This costs $O(N^{3/2})=O(B^{3/2})$ queries including
the certificate. Add the endpoint rows and remove duplicates by
original labels before contracting to form $D_{st}$.

On the certificate event, enlarge the auxiliary certificate subgraph
to $D\subseteq A$ by adding all edges within the two cliques and
all copy-zero edges and exits represented by the endpoint rows.
This step is for the proof alone. An exit learned at its outside
endpoint has a unique position at its low endpoint, even when we do
not know that position. The quantifier over intermediate graphs in
Theorem~\ref{thm:certificate} permits exactly this enlargement.

Take a minimum cut in $D_{st}$. Write $S$ for its side away from $o$,
and $v$ for the terminal on this side. In $D$ take the shore
$T=\{x^0:x\in L\cap S\}$. If $v\in L$, then
$c_D(T)=c_{D_{st}}(S)\le4B$ by isolating $v$.
If $v\notin L$, let $g$ count its edges to other non-low vertices
before contraction, including the opposite terminal if applicable.
These $g$ edges cross regardless of the low placements. The only
other change is that exits to $v$ now point to the side of $o$, so
\[
 c_D(T)=c_{D_{st}}(S)-g+
 \sum_{x\in L\cap N_G(v)}(2\cdot\one_{\{x\in S\}}-1)
 \le 2|L|.
\]
Indeed, isolating $v$ shows $c_{D_{st}}(S)-g\le |L|$.
Writing $H_A$ for the original auxiliary certificate, we have
$c_{H_A}(T)\le c_D(T)<4N$ in both cases.

No clique vertex has positive gain, since it has $M-1$ same-side
clique neighbors and at most $|L|$ opposite neighbors. No copy-one
vertex has a crossing. At a copy-zero low nonterminal the gain
differs from that in $D_{st}$ by at most two, since only a non-low
$v$ can have changed sides. Its gain in $D_{st}$ is nonpositive
by optimality. As $\lceil\sqrt N\rceil>2$, the set $F$ supplied by
the certificate contains only copies of low terminals.

Every omitted edge of $G_{st}$ has no terminal endpoint and
corresponds to an omitted copy-zero edge or exit of $D$.
Its auxiliary endpoints lie in one part, since all external edges
were retained. Neither endpoint moves, so the edge does not cross
$T$, and its original counterpart does not cross $S$. Hence
$c_{G_{st}}(S)=c_{D_{st}}(S)$. Inclusion gives equality of minima
for every request on this one event.
\end{proof}

\subsection{Undoing the contraction}

For each $x\notin L$ let $b_x$ denote two plus the number of retained
edges from $L$ to $x$, including those from the endpoint rows.
Since each such row contributes at most $|L|$ exits when its endpoint
is outside $L$, and at most $4B$ otherwise,
\[
 b_x\le B+2,\qquad \sum_{x\notin L} b_x=O(n+B^{3/2}+uB).
\]
These bounds are fixed for the whole list. Undoing the contraction
in any integral flow on $D_{st}$ leaves a signed imbalance at each
nonterminal $x\notin L$ of absolute value at most $b_x$.
Indeed, besides the retained exits, only edges to $s,t$ can contribute.
The imbalances sum to zero by conservation at $o$.

For each $x\in P$ store $b_x+2$ distinct core neighbors. There are
at least $d_x-B\ge3B+1$ to choose from. When $x$ is a nonterminal,
transfer each unit of its imbalance along a different stored edge,
avoiding both terminals. Orient the edge to cancel that unit at $x$.
These edges were loops under contraction, and different vertices of
$P$ use different edges. At each core vertex $y$ put
\[
 \ell_y=b_y+\#\{\text{stored edges from }P\text{ ending at }y\}.
\]
This bounds the residual absolute imbalance whenever $y$ is a
nonterminal. We have $\ell_y\le 2B+2$ and
$\sum_{y\in C}\ell_y=O(n+B^{3/2}+uB)$, independently of which
request and flow we serve.

\begin{lemma}\label{lem:expand}
At each $y\in C$ independently choose $t_y=40(\ell_y+1)$ distinct
uniform core neighbors. With probability $1-o(1)$ the undirected
union of the chosen edges, after deletion of up to two arbitrary vertices,
can route every zero-sum integral imbalance vector on the remaining
vertices with absolute entries bounded by the corresponding $\ell_y$.
\end{lemma}
\begin{proof}
Condition on the earlier choices. We have
$t_y\le80B+120\le0.95n$. Fix $S\subset C$ of size
$1\le j\le |C|/2$. Write $r=j/n$, $p=20r/19$,
$T=\sum_{y\in S}t_y$, and let $X$ count draws from $S$ landing in
$S$. The probability that any specified $a$ draws are all internal
is at most $p^a$ by sampling without replacement within each row
and independence across rows. Expanding the product over the
internal-hit indicators $I_i$ gives, for $z\ge1$,
\[
 \E[z^X]=\E\left[\prod_i(1+(z-1)I_i)\right]\le(1+p(z-1))^T .
\]
Taking $z=1/p$ yields
\[
 \Pr[X\ge3T/4]\le ((2-p)p^{3/4})^T\le r^{T/10}.
\]
For the last inequality, $(2-p)p^{13/20}$ increases up to $10/19$
and $(28/19)(10/19)^{3/4}<2^{-1/10}$. Since $T\ge40j$, summing
over sets costs at most $\sum_{1\le j\le n/2}(\mathrm e(j/n)^3)^j=o(1)$.
For $j\le\sqrt n$ the base is at most $\mathrm e n^{-3/2}$, and
after that it is at most $\mathrm e/8$.

Each outgoing draw from $S$ supplies a distinct undirected crossing
edge, even if the reverse row also chose it. Thus every such $S$
has at least $10\sum_{y\in S}(\ell_y+1)$ crossing edges. In any cut
after deletion take the smaller shore $S$. It lost at most $2j$
crossings, leaving capacity at least $\sum_{y\in S}\ell_y$.
This bounds the absolute net imbalance on either side. Join a new
source to the vertices with surplus and the vertices with deficit
to a new sink with capacities equal to their absolute imbalances.
The cut inequalities give an integral flow of the total surplus by
max-flow min-cut. Cancel opposite uses of undirected edges.
\end{proof}

Apply Lemma~\ref{lem:expand} after excluding the current core terminals.
Core edges between nonterminals were loops under contraction and
are disjoint from the transfers out of $P$. Consequently we can lift
an integral maximum flow of $D_{st}$ to the input graph, giving
\[
 \lambda_{st}(G)\le\lambda_{st}(G_{st})=
 \lambda_{st}(D_{st})\le\lambda_{st}(G).
\]
All learned edges can be reused with fresh capacities for the next pair.

For both sampling steps visit positions of a row in independent
random order until enough core neighbors appear. With $q$ eligible
positions out of $d$, the expected number of queries for $t\le q$
hits is $t(d+1)/(q+1)$ by symmetry of the $q+1$ gaps. In both
steps $q\ge3d/4$. The total expected sampling cost is therefore
$O(n+B^{3/2}+uB)$. Enforce the retained edge bound, abort on failed
checks, and cap sampling at ten times a uniform upper bound on its
conditional expectation. Markov's inequality, Lemma~\ref{lem:virtual}
and Lemma~\ref{lem:expand} give total failure probability at most
$1/10+1/10+o(1)<1/3$. Including the initial rows, the worst-case
query cost is $O(nu+(h/n)^{3/2})$.

\section{Missing edges and hidden matchings}\label{sec:missing}

\subsection{Finding the flows with fewer than \texorpdfstring{$n/8$}{n/8} missing edges}

For $1\le h<n/8$, at most $2h$ vertices are deficient, meaning
their degree is below $n-1$. Find them with Lemma~\ref{lem:list}
using $O(\sqrt{nh})$ queries. Suppose $a$ of them are endpoints
of requests. In their rows find all positions pointing into the
deficient set. The search domain has at most $an$ positions and
at most $2ah$ hits, so a second application of Lemma~\ref{lem:list}
costs $O(a\sqrt{nh})$ queries. Keep the neighbor label at each
verified hit. Every vertex outside the deficient set is universal.
This determines every requested endpoint's neighborhood. Since
$a\le\min\{u,2h\}$, the cost is $O(\min\{u,h\}\sqrt{nh})$.
The two searches together fail with probability at most $1/5$.

Orient a request from the endpoint of smaller degree to the other.
Use the direct edge if present and all two-edge paths through common
neighbors. Match the remaining source neighbors injectively to the
remaining sink neighbors, possible by the degree order. The two
residual sets are disjoint and contain no universal vertex. Pick one
universal vertex $w$ outside the current pair. For every matched
$x,y$ send one unit along $s,x,w,y,t$. The internal edges at $w$
are all distinct and avoid the two terminal edges of its own
two-edge path. This attains the smaller degree. Reverse the flow
if required by the request.

\subsection{One missing edge}

Fix a request $s,t$ and omit $sx$ with $x\notin\{s,t\}$.
Allow every permutation of row $s$. In each other row put $s$ last
if present and list the other neighbors in fixed order. The direct
edge and all paths of length two attain $d_s$, since $t$ is universal.
Every maximum flow therefore reveals $x$ by saturation.

Relate such an input to each choice $y\notin\{x,s,t\}$ by replacing
$y$ in place by $x$ in row $s$ and moving the omission to $sy$.
The relation is symmetric of degree $n-3$. In row $s$ a changed
address determines the swap. Elsewhere only degrees and final slots
can change. At vertex $v\ne s$ the multiplicity is one on the input
with $sv$ present, since only choosing $v$ as the new omission changes
that row. On the other input it is at most $n$. Lemma~\ref{lem:multi}
gives $\Omega(\sqrt n)$.

\subsection{Hiding a matching of missing edges}

Suppose $2\le h<\delta n^2$. Put
\[
 H=\min\{h,\lfloor n/16\rfloor\},\qquad
 a=\min\{H,\lceil u/2\rceil\},\qquad f=\lfloor n/4\rfloor .
\]
Choose $a$ sources from the larger color class of the spanning forest
in Section~\ref{sec:middle}, each with a requested partner in the
other class. Choose disjoint sets $A,B'$ of size $H$ each, with the
sources in $A$ and all chosen partners outside both. Omit a perfect
matching between $A$ and $B'$. Reserve $f$ universal vertices, called
fillers, outside these sets and the chosen partners. Put the remaining
$h-H$ omissions in fixed positions among the at least
$n-3H-f\ge9n/16$ unused vertices. Every chosen partner is universal.
As in the one-hole construction, every designated source reveals
its missing mate in every valid output.

A direct exchange of mates could change a position at which either
answer identifies the exchanged pair. We use a filler in each
affected row so that the two ends of a changed address have different
multiplicity bounds. Allow all permutations of all rows. Transpose
the missing mates of two vertices of $A$, at least one a source.
In each of the four affected rows independently choose a filler $w$.
If $x$ was missing and $y$ will be missing in that row, make the
following replacements at the two indicated positions.
\[
\begin{array}{c|cc}
 & \text{old position of } y & \text{old position of } w\\
\hline
\text{before} & y & w\\
\text{after} & w & x
\end{array}
\]
The same four fillers reverse the operation. The new matching
identifies the transposition given the old matching, and the old
positions of the newly missing labels identify the four fillers
in the new rows. Thus different choices give distinct inputs.
Every transposition changes a required output, and the relation
has degree
\[
 d=\left(\binom H2-\binom{H-a}2\right)f^4
   =\tfrac12 a(2H-a-1)f^4\ge aHf^4/4 .
\]

At a changed address one input holds a filler and the other a label
from the opposite matching set. On the latter input the row and
that label identify both matching edges to exchange, leaving at most
$f^4$ choices. On the filler input the address fixes the filler
in this row, leaving at most $(H-1)f^3$ choices. This applies on
both sides of the matching, including rows of $B'$. No degree
changes. Lemma~\ref{lem:multi} gives
\[
 \Omega\left(\frac{aHf^4}{\sqrt{Hf^7}}\right)
 =\Omega(a\sqrt{Hf}).
\]
For $h<n/8$, $H=\Theta(h)$ and $a=\Theta(\min\{u,h\})$.
For $h\ge n/8$, $H=\Theta(n)$ and $a=\Theta(u)$, giving
$\Omega(nu)$.

\subsection{An isolated component}

For $n/8\le h<\delta n^2$ it remains to force $(h/n)^{3/2}$ queries.
If $h/n<512$ the endpoint bound suffices. Otherwise set
$N=\lfloor h/(4n)\rfloor\ge128$ and repeat the single-pair layered
construction of Section~\ref{sec:middle} on a set of $N$ vertices
containing one prescribed pair, with $d=\lfloor\sqrt N/8\rfloor$
and $L=\lfloor N/(8d)\rfloor$. Omit all edges between this set and
its complement. The number of missing edges touching the set is
fixed and at most $Nn\le h/4$. Place the remaining omissions in
the complement, possible since $h<\delta n^2$. Recovering all
switches costs $\Omega(N^{3/2})$ queries. Taking the larger of the
two lower bounds finishes Theorem~\ref{thm:density}.

\section{Discussion}

A vertex cover of the requests gives starting points for exploring
a sparse graph. At constant density bounded away from one, even a
star of requests can force us to learn an entire row per leaf.

The sparse, constant-missing-fraction and edge-cap bounds also hold
for sorted arrays. The missing-matching lower bound uses arbitrary
row orders. With one missing edge and one request, sorted rows allow
binary search for a missing neighbor of either deficient terminal in
$O(\log n)$ queries. If both terminals are universal, all two-edge
paths and the direct edge are known. What is the exact complexity
near completeness in sorted arrays?

\paragraph{Time per updated pair.}
For batches of at most $K$ edits in total, polynomial classical
preprocessing of the record in Section~\ref{sec:stars} and polynomial
space suffice to answer a pair value in time polynomial in $K+1$
and $\log n$ without further input queries. For $K=0$ tabulate the
values. Otherwise give each $x\in V$ a pool of $n$ private vertices
adjacent to its center in $J$. Replace its spoke by links from $x$
to the first $a_x$ of them. Minimizing over the private vertices
recovers the spoke cost. An internal edit toggles one link per
endpoint as its prefix length changes by one. External edits act
directly. Track the touched lengths locally and cancel repeated
toggles in pairs by sorting. This takes $O(K\log(2K))$ time and
leaves at most $2K$ edits to a simple unit graph of order $O(n^2)$.

Fix any correct record. For each pair build $r=\lceil C(K+1)\log n\rceil$
independent copies of the oracle of Choudhary and Saggi~\cite[Theorem 6.3]{cs}
with Steiner set $\{s,t\}$ and budget $2K$. Its Steiner cut value is
the pair value. Fix independent query tapes as well. Reset each tape
for every batch and undo writes using a log. For a fixed pair and
batch each copy succeeds with high probability. Thus majority fails
with probability $e^{-\Omega(r)}$. A union bound over at most
$n^2(K+1)(2n^2)^K$ choices gives simultaneous success at least $9/10$
for large enough $C$, without independence across batches. Including
record construction gives at least $(9/10)^2>2/3$ overall.

Can we retain these query and response bounds using only
$\OO(n^{3/2}+nK)$ words?

\section*{AI methodology}
We used OpenAI Codex, a generative artificial intelligence (aka AI)
tool, throughout the research and writing. It helped develop the
partition and sampling algorithms, derive the cut and flow arguments,
construct lower-bound instances, and draft and revise the text and
figure. It also helped identify related work and compare theorem
statements and oracle models.

Separate Codex sessions checked candidate arguments for counterexamples
and gaps, including the quantifiers in the certificate and the lifting
of flows after contraction. Codex also generated and ran small-instance
checks of the two graphs in Figure~\ref{fig:pair}, the cut identities,
the adjacency encodings and the exchange relation. The proofs in the
paper are independent of these finite checks.


\begin{thebibliography}{LRLT26b}
\bibitem[AKL+25]{gh} A. Abboud, R. Kyng, J. Li, D. Panigrahi, M. Probst Gutenberg, T. Saranurak, Weixuan Yuan and Wuwei Yuan.
\href{https://arxiv.org/abs/2507.20354}{Deterministic Almost-Linear-Time Gomory-Hu Trees}. 2025.
\bibitem[AKT21]{akt} A. Abboud, R. Krauthgamer and O. Trabelsi.
\href{https://arxiv.org/abs/2110.15891}{Friendly Cut Sparsifiers and Faster Gomory-Hu Trees}. 2021.
\bibitem[Amb00]{amb} A. Ambainis. \href{https://arxiv.org/abs/quant-ph/0002066}{Quantum lower bounds by quantum arguments}. 2000.
\bibitem[BBHT96]{bbht} M. Boyer, G. Brassard, P. H{\o}yer and A. Tapp.
\href{https://arxiv.org/abs/quant-ph/9605034}{Tight bounds on quantum searching}. 1996.
\bibitem[BG26]{bg} A. Buraczewski and P. Gawrychowski.
\href{https://arxiv.org/abs/2612.33517}{Deterministic Maximum $s$-$t$ Flow Using $\widetilde O(n^{3/2})$ Cut Queries}. 2026.
\bibitem[BP21]{bp} S. Baswana and A. Pandey.
\href{https://arxiv.org/abs/2011.03291v2}{Sensitivity Oracles for All-Pairs Mincuts}. Version 2, 2021.
\bibitem[BKP26]{bkp} K. Bhanja, Y. Kenneth-Mordoch and A. Petruschka.
\href{https://arxiv.org/abs/2609.31290}{An Optimal Structure for All-Pairs Nearest Mincuts and Sensitivity Oracles for Edge Insertions}. 2026.
\bibitem[BPP26]{bpp} K. Bhanja, M. Parter and A. Petruschka.
\href{https://arxiv.org/abs/2611.06478}{Beyond Gomory-Hu: All-Pairs $\times$ All-Pairs Mincuts in $O(n)$ Space}. 2026.
\bibitem[CS26]{cs} K. Choudhary and L. Saggi.
\href{https://arxiv.org/abs/2612.22792}{Sensitivity Oracles for Isolating Min-Cuts and Steiner Min-Cuts beyond Two Edge Updates}. 2026.
\bibitem[GH61]{ghoriginal} R. E. Gomory and T. C. Hu.
\href{https://doi.org/10.1137/0109047}{Multi-terminal network flows}.
\emph{Journal of the Society for Industrial and Applied Mathematics}, 9(4), 551--570, 1961.
\bibitem[Hoe63]{hoeffding} W. Hoeffding.
\href{https://doi.org/10.1080/01621459.1963.10500830}{Probability inequalities for sums of bounded random variables}.
\emph{Journal of the American Statistical Association}, 58(301), 13--30, 1963.
\bibitem[KK26]{kk} Y. Kenneth-Mordoch and R. Krauthgamer.
\href{https://arxiv.org/abs/2511.10036}{Faster All-Pairs Minimum Cut: Bypassing Exact Max-Flow}. Version 2, 2026.
\bibitem[LF26]{lf} W. Lee and C. Fan.
\href{https://arxiv.org/abs/2612.38431}{Quantum Sparsification for Exact Single-Failure Strong Connectivity}. 2026.
\bibitem[LRLT26a]{cutdense} T. Lu, R. Ren, S. Liu and K. Tang.
\href{https://arxiv.org/abs/2611.17845v2}{Tight Quantum Query Bounds for Minimum Cut and Multicut on Dense Graphs}. Version 2, 2026.
\bibitem[LRLT26b]{cut} T. Lu, R. Ren, S. Liu and K. Tang.
\href{https://hexagonmath.org/2612.07266v1}{Tight Quantum Query Bounds for Minimum Cut and Multicut}.
Hexagon 2612.07266v1, 24 December 2026.
\bibitem[Sen26]{laif} S. Senge.
\href{https://arxiv.org/abs/2612.01141}{LAIF: Autoresearch for the Rest of Us. A Framework for Open Computational Problems, with its Results of October and November 2026}. Sections 10.12.4, 10.12.5 and 10.33.41, 2026.
\bibitem[BCK+23]{mcf} J. van den Brand, L. Chen, R. Kyng, Y. P. Liu, R. Peng, M. Probst Gutenberg, S. Sachdeva and A. Sidford.
\href{https://arxiv.org/abs/2309.16629}{A Deterministic Almost-Linear Time Algorithm for Minimum-Cost Flow}. 2023.
\end{thebibliography}
\end{document}